\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\sxdeg}{sxdeg}
\DeclareMathOperator{\CP}{CP}
\title{A Ten-Dimensional Compact Convex Semialgebraic Set Without a Semidefinite Lift}
\author{requirebuzz}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
We construct an explicit compact convex semialgebraic set of affine dimension ten that admits no finite semidefinite lift. It is the closed convex hull of a rational parametrization in three positive variables. The obstruction is an eleven-term polynomial that is nonnegative on the nonnegative orthant but remains outside the sum-of-squares cone after every positive integral power substitution. We use the same obstruction to classify semidefinite lifts for partial observations of nonnegative rank-one matrices with within-row quadratic moments. The observation graph must be a forest with row degree at most three; in that case the optimal block size is one plus the maximum row degree.
\end{abstract}

\section{A fixed-support obstruction}
\begin{lemma}\label{lem:obstruction}
For every $b>1$, the polynomial
\[
F_b(t,x,y)=1+2(t-1)x+(t-1)^2x^2+2(b-t)y+(b-t)^2y^2
\]
is nonnegative on $x,y\geq0$ for all real $t$. For every integer $d\geq1$, the polynomial $F_b(T^d,X^d,Y^d)$ is not a sum of squares of real polynomials.
\end{lemma}
\begin{proof}
If $t\leq b$, group the constant and the terms in $x$ as a square; the other two terms are nonnegative. If $t\geq b$, group the constant and the terms in $y$ as a square instead.

Suppose the substituted polynomial equals $\|Q(T,X,Y)\|^2$, where $Q$ is a polynomial vector. The total degree of each component in $(X,Y)$ is at most $d$, since the sum of the squares of the highest-degree homogeneous parts cannot vanish identically. The restriction to $Y=0$ is the square of $1+(T^d-1)X^d$, so every component vanishes at $X=(1-T^d)^{-1/d}$ for $0<T<1$. Put $Z=1/X$. Each component of $Z^d Q(T,1/Z,0)$ has degree at most $d$ in $Z$ and vanishes at the analytic branch $Z=(1-T^d)^{1/d}$. The polynomial $Z^d-(1-T^d)$ is irreducible over $\mathbb R(T)$ by Eisenstein at $T-1$. Equivalently, evaluating in the field of meromorphic germs along that branch has kernel generated by this irreducible polynomial. The coefficient of $Z^d$ in the vector polynomial is $Q(T,0,0)$, so division yields
\[
 Q(T,X,0)=v\bigl(1+(T^d-1)X^d\bigr).
\]
Here $Q(T,0,0)=v$ is a constant unit vector: the sum of its squared polynomial components is identically one. The restriction to $X=0$ works in the same way, now with $T>b^{1/d}$ and Eisenstein at $T-b^{1/d}$ for $Z^d-(T^d-b)$. It gives $Q(T,0,Y)=v(1+(b-T^d)Y^d)$ with the same $v$.

At $T=1$, the squared norm is independent of $X$. Each component of $Q(1,X,1)$ is a bounded polynomial in $X$ and hence constant; evaluating at $X=0$ gives $bv$. Set $X=R$, $Y=1$, and $T_R=(1+R^{-d})^{1/d}$. The change from $T=1$ in the part of $Q$ independent of $Y$ is exactly $v$. Each term involving $Y$ has $X$-degree at most $d-1$, so its change is $O(R^{-1})$ because $T_R-1=O(R^{-d})$. Consequently $Q(T_R,R,1)\to (b+1)v$ as $R\to\infty$. But the squared norm has limit
\[
 4+2(b-1)+(b-1)^2=b^2+3,
\]
which differs from $(b+1)^2$ by $2(b-1)>0$.
\end{proof}

For $b=2$, the two limits are $9$ and $7$. The boundary $b=1$ behaves differently: $F_1=(1+(t-1)(x-y))^2+2(t-1)^2xy$ becomes a sum of squares after each even power substitution.

\section{Compactification and dimension}
\begin{theorem}\label{thm:ten}
For $t,x,y>0$, set
\[
 m(t,x,y)=(1,x,tx,x^2,tx^2,t^2x^2,y,ty,y^2,ty^2,t^2y^2).
\]
Let $s$ denote the sum of the coordinates, and put
$K=\overline{\conv}\{m(t,x,y)/s(m(t,x,y)):t,x,y>0\}$.
Then $K$ is a compact convex semialgebraic set of affine dimension ten with no finite real semidefinite lift.
\end{theorem}
\begin{proof}
The normalized image lies in the standard simplex and is semialgebraic. Carath\'eodory's theorem and quantifier elimination give semialgebraicity of its convex hull, and the closure is semialgebraic as well. The eleven distinct monomials are linearly independent on the open orthant. Normalization by a positive scalar does not change the linear span, so the image spans $\mathbb R^{11}$. Since it lies in $s=1$, it affinely spans that ten-dimensional hyperplane; deleting the first coordinate is an affine isomorphism onto $\mathbb R^{10}$.

Let $C=\cone K$, a closed cone with compact base $K$. The dual $C^*$ is the cone of polynomials supported on the eleven exponents and nonnegative on the nonnegative orthant; the boundary follows by continuity. If $K$ had a lift, homogenizing its affine constraints with a scalar $\rho\geq0$ would give a lift of $C$. Indeed, a feasible lift with $\rho=0$ projects to a recession direction of $K$, which is zero because $K$ is bounded. Duality then gives a lift of $C^*$ by \cite[Remark~3.17]{bkt}. By \cite[Theorem~3.15 and Remark~3.16]{bkt}, a lift of $C^*$ would imply that every such orthant-nonnegative polynomial becomes a sum of squares under a common even power substitution. The passage from the orthant to all real space uses the doubled support. This contradicts Lemma~\ref{lem:obstruction}.
\end{proof}

Scheiderer's \cite[Section~5.1]{sch} asks for the smallest dimension of such a convex semialgebraic set, gives a fourteen-dimensional construction in the paper, and mentions an eleven-dimensional construction. Theorem~\ref{thm:ten} is smaller than those examples. We do not claim that ten is the smallest possible dimension, nor that no smaller example was previously published. All statements concern exact real lifts.

\section{Rank-one observations with within-row moments}
Let $B=(I,J;E)$ be a finite simple bipartite graph, with row vertices $I$ and column vertices $J$. For positive factors set $z_{ij}=a_i b_j$ on the observed edges, and let
\[
 M_B(z)=\bigl(1,\ (z_{ij})_{ij\in E},\
     (z_{ij}z_{ik})_{i\in I,\ j,k\in N(i),\ j\leq k}\bigr).
\]
Here $j\leq k$ refers to a fixed column order. Let $C_B$ be its closed conical hull and let $K_B=C_B\cap\{s=1\}$. We write $\sxdeg$ for the least maximal size among the positive semidefinite blocks in a finite lift, with value $\infty$ if no such lift exists.
\begin{theorem}\label{thm:graph}
If $E\ne\varnothing$ and $\Delta_I=\max_{i\in I}\deg(i)$, then
\[
 \sxdeg(C_B)=\sxdeg(K_B)=
 \begin{cases}
 1+\Delta_I & \text{if $B$ is a forest and $\Delta_I\leq3$,}\\
 \infty & \text{otherwise}.
 \end{cases}
\]
The dual cone has the same extension degree. There is no restriction on column degrees. For $E=\varnothing$, $C_B$ is a ray and $K_B$ a point.
\end{theorem}
\begin{proof}
The coordinates are nonnegative, so $K_B$ is compact and is a base of $C_B$. Slicing and the homogenization from Theorem~\ref{thm:ten} preserve the block-size bound, with at most an additional block of size one.

\paragraph{A cycle obstructs every finite lift.}
Choose a shortest cycle and write $p_l=z_{i_lj_l}$ and $q_l=z_{i_lj_{l+1}}$ for its $k$ rows, with cyclic indexing. The positive edge values on the cycle satisfy $\prod_l p_l=\prod_l q_l$. Conversely, this identity is sufficient for positive factors on the cycle: fix the first column factor and solve for the remaining factors successively. A shortest cycle has no chord.

Take the exposed zero face of the nonnegative linear functional whose evaluation on generators is
\[
 H=\sum_{l=3}^k \bigl((p_l-1)^2+(q_l-1)^2\bigr).
\]
For $k=2$ take the whole cone. Project the face onto the constant, linear and within-row quadratic coordinates of $(p_1,q_1)$ and $(q_2,p_2)$. We show that the image is exactly $C_{K_{2,2}}=C$ from Theorem~\ref{thm:ten}. On strictly positive selected rows, the relevant equation is $p_1p_2=q_1q_2$ and the two rows are $(x,tx)$ and $(y,ty)$.

For the first inclusion, normalize the generators by their coordinate sums. Their closure is compact, and the convex hull of that closure is the compact base. Hence the zero face of the base is the convex hull of its limiting normalized generators on which $H=0$. Write a normalized generator's coordinates as $h^2,hw_e,w_e w_f$, where $h=s(M_B(z))^{-1/2}$, $w_e=h z_e$, and $e,f$ share a row for quadratic coordinates. The quantities $h,w_e$ can be read continuously from the constant and diagonal quadratic coordinates. If the limit has $h>0$, the zero-face constraints give $w_e=h$ on the fixed edges. Passing to the limit in the cycle equation yields a nonnegative selected matrix of rank at most one, a limit of strictly positive rank-one matrices. If the limit has $h=0$, only its within-row quadratic coordinates remain. The quadratic block of each selected row belongs to $C$ with all other coordinates zero: approximate the nonnegative rank-one matrix with just that row nonzero by positive rank-one matrices, dilate its rows by $R$, and scale the moment vector by $R^{-2}$. The sum of the two separate row blocks is the required point of $C$.

For the reverse inclusion, extend a positive rank-one pair with all remaining cycle edges equal to $1$, then send the factors off the cycle to zero. Since the cycle has no chord, the resulting point in $C_B$ has only the selected coordinates and the additional unit coordinates on the other cycle rows. For a convergent sequence of normalized generators of $C$, apply the same extension, scaling by the original normalizer from $C$. The extra coordinates are zero or equal to the normalized constant coordinate, so the extension converges inside the face. Taking convex and conical combinations gives the reverse inclusion without assuming that a projection of a closed cone is closed. Theorem~\ref{thm:ten} excludes any finite lift of this image and hence of $C_B$.

\paragraph{Forests and the degree restriction.}
When $B$ is a forest every assignment of positive edge values is realizable: start each tree with one factor $1$ and solve for newly encountered factors by division. Write $\rho$ for the constant coordinate, and $v_i,W_i$ for the first and second moments of row $i$. Then
\begin{equation}\label{eq:cp}
 C_B=
 \left\{(\rho,(v_i,W_i)_i):
 \begin{pmatrix}\rho&v_i^\top\\v_i&W_i\end{pmatrix}
 \in\CP_{1+\deg(i)}\ \text{for all $i$}\right\},
\end{equation}
where $\CP_r$ is the cone of sums of outer products of nonnegative $r$-vectors. This cone is closed by the compactness of its trace-one base. Necessity follows from the generators. For sufficiency decompose each block as a sum of $(s,u)(s,u)^\top$ with nonnegative $(s,u)$. A term with $s=0$ is realized in the closure with only that row nonzero in degree two, using a row dilation and inverse square normalization. For $\rho>0$, the terms with $s>0$ prescribe a distribution on each row with values $u/s$ and probabilities $s^2/\rho$. Take the product of these distributions and weight its moment vector by $\rho$. Zero edge values are limits of positive ones in a forest. When $\rho=0$, only the $s=0$ terms are needed.

Regardless of whether $B$ is a forest, projection to any one row and the constant coordinate yields the full cone $\CP_{1+\deg(i)}$. For $(s,u)$ with $s>0$, realize the row $u/s$ and scale the generator by $s^2$; column factors are free and can approach zero. For $s=0$, the same dilation as above gives the pure degree-two term. Necessity again follows by closedness of the completely positive cone. For degree at least four this projection has no finite lift, by the nonrepresentability of the copositive cone of size at least five and duality \cite[Corollary~3.18 and Remark~3.17]{bkt}.

For $r\leq4$, $\CP_r$ is the intersection of the positive semidefinite cone with entrywise nonnegative matrices. The proof below recalls this fact. Hence \eqref{eq:cp} gives a lift with blocks of size at most $1+\Delta_I$. Averkov's \cite[Corollary~16]{av} gives $\sxdeg(\CP_r)\geq r$, so the projection to a maximum-degree row proves optimality. The duality assertion follows from invariance of the extension degree under duality of closed pointed cones in their linear span \cite[eq.~(9)]{av}.
\end{proof}

\paragraph{Why the two matrix cones agree in size at most four.}
Consider an extreme ray of the cone of positive semidefinite entrywise nonnegative matrices. Remove zero rows and matching columns. The graph of nonzero off-diagonal entries is connected, since otherwise the matrix decomposes by components. If the surviving size is $m\leq4$, at most $\binom{m}{2}-(m-1)\leq3$ independent off-diagonal entries vanish. If the rank were at least three, write the matrix as $UU^\top$ with $U$ of full column rank. There is a nonscalar symmetric matrix $L$ such that $(ULU^\top)_{ij}=0$ in these positions: the space of symmetric matrices has dimension at least six. For sufficiently small $\epsilon>0$, both $U(I\pm\epsilon L)U^\top$ stay positive semidefinite and entrywise nonnegative. They are not on the original ray, contradicting extremality. The rank is therefore at most two. Plane vectors with pairwise nonnegative inner products lie in one quadrant after a rotation: take one vector at angle zero, place all angles in $[-\pi/2,\pi/2]$, and use the pairwise condition on the two extreme angles. Such a Gram matrix is completely positive. The trace-one base is compact, so its extreme points generate the whole base.

\paragraph{A direct proof of the known block-size lower bound.}
For $r=m+1$, $m\geq1$, consider $u_t=(1,t,\dots,t^m)$ for positive integers $t$. A nonnegative functional on $\CP_r$ vanishes at $u_tu_t^\top$ exactly for the $m$ integers in a prescribed set $S$: take the functional with coefficient matrix $aa^\top$, where $a$ is the coefficient vector of $\prod_{s\in S}(t-s)$. Suppose a lift used blocks of size at most $m$, and let $U_{t,j}$ be the range of its chosen lift for $u_tu_t^\top$ in block $j$. One can restrict every block to the span of its feasible ranges, and then average finitely many feasible lifts to obtain strict feasibility on all restricted blocks. Strong duality expresses the nonnegative functional by a sum of positive semidefinite block pairings, since its minimum is zero. Thus every $U_{s,j}$, $s\in S$, lies in the kernel of the corresponding dual block; for $t\notin S$ some $U_{t,j}$ is not contained in $\sum_{s\in S}U_{s,j}$.

Apply the infinite Ramsey theorem successively for subset sizes $1$ through $m+1$, coloring by the finite list of dimensions of the sums in each block. In the resulting infinite subset these dimensions depend only on subset size, for each block. Starting at dimension zero, they increase at most to $m$. If an increase stops, adding any new element to one fixed set of that size leaves its span unchanged, so every larger size has the same dimension. In particular dimensions at sizes $m$ and $m+1$ coincide in all blocks. This contradicts the noncontainment just proved. This is the neighborliness lower bound of \cite{av} in the completely positive case.

\section{An eleven-element support on all of real space}
Let $s_*$ be the least cardinality of a support for which the cone of globally nonnegative polynomials has no finite real semidefinite lift, the support-size question in \cite[before Corollary~3.22]{bkt}. If $S$ is the eleven-element support above, doubling all exponents identifies the orthant-nonnegative cone on $S$ with the globally nonnegative cone on $2S$, by $f(x)\mapsto f(x_1^2,x_2^2,x_3^2)$. The obstruction therefore gives $s_*\leq11$; \cite[Corollary~3.22]{bkt} gives the lower bound $s_*\geq6$. No claim of optimality is made.

\appendix
\section{A direct proof of the lift-to-squares implication}
The following argument supplies the implication used above without invoking the fixed-support theorem. Suppose $C$ has a finite lift $Z\succeq0$, $AZ=b_0$, $\pi(Z)=LZ+c$. Restrict to the span of the feasible ranges and average finitely many feasible matrices to attain strict feasibility. For each $\ell\in C^*$, conic strong duality gives a positive semidefinite $B$ such that $\ell(\pi(Z))=\operatorname{tr}(BZ)$ on feasible matrices: the minimum of the primal objective is zero and strong duality attains its dual optimum. At each $p=(t,x,y)>0$, choose the feasible $Z$ over $m(p)$ of least Frobenius norm. It exists and is unique by closedness and strict convexity, and its entries are semialgebraic by quantifier elimination. The entries of its positive semidefinite square root are semialgebraic as well. Let $U$ be their finite-dimensional real span. Then $\ell(m(p))$ is a sum of at most a fixed number of squares of elements of $U$.

Choose positive $\lambda_i$ linearly independent over $\mathbb Q$, and set $D_h p=(h^{\lambda_i}p_i)_i$. For any semialgebraic predicate in $p$, its eventual truth value on $D_hp$ as $h\downarrow0$ does not depend on fixed $p>0$. Indeed the lowest weight monomial of a nonzero polynomial is unique, and its coefficient determines the eventual sign. Every semialgebraic $g$ thus vanishes eventually along each such ray, or has a leading term
\begin{equation}\label{eq:germ}
 h^{-\lambda\cdot\alpha}g(D_hp)\longrightarrow a p^\alpha,
 \qquad \alpha\in\mathbb Q^3,\quad a\ne0.
\end{equation}
To see this, the graph of $g$ has empty interior and therefore lies in the zero locus of a nonzero polynomial obtained by multiplying the nonzero polynomials defining its graph. Otherwise a graph point where none vanished would have a full-dimensional neighborhood with the same sign conditions. For $p=(1,1,1)$ and $g\ne0$ along the path, choose a term of maximum absolute value in this polynomial identity. At least one other has absolute value at least the maximum divided by the number of remaining terms. On a subsequence fix these two terms $p^i g^k$ and $p^{i'}g^{k'}$. Distinct monomials with equal $k$ cannot have comparable values, by rational independence of the weights. Thus $k\ne k'$, and comparability gives \eqref{eq:germ} along a further subsequence at $p=(1,1,1)$, with $\alpha=(i'-i)/(k-k')$ and a finite nonzero limit $a$. For each rational $r$, the condition $g(p)/p^\alpha>r$ is semialgebraic; its eventual truth value after substitution is independent of $p$. Choosing $r$ strictly below and above $a$ transfers the subsequential inequalities to eventual inequalities and proves the full limit at each fixed $p$.

Quotient $U$ by the eventual-zero germs and choose a basis with distinct leading weights. To obtain it, pick the least weight in a finite generating basis and pass to the kernel of the linear functional taking the coefficient of that weight. Continue in descending dimension; rational independence ensures that an equal weight for rational exponents means an equal exponent. Write $F_b(D_h^{-1}p)$ as a sum of squares from $U$, which is allowed since this rescaling preserves nonnegativity and the support. Substitute $D_hp$ and normalize each basis element by its own leading power of $h$. The resulting basis converges pointwise to independent monomials multiplied by nonzero constants. Choose finitely many positive evaluation points where this limiting evaluation matrix is invertible; such points exist by linear independence. Eventual-zero germs vanish at those points for sufficiently small $h$. Each square root is bounded in absolute value by $\sqrt{F_b(p)}$ at each point, so all its coefficients in the normalized basis are bounded. A joint convergent subsequence, used at each fixed $p$, expresses $F_b$ as a sum of squares of finite linear combinations of rational-exponent monomials.

No square root can have a negative exponent in any variable: fix the other two variables at positive values where the coefficient of the smallest such exponent does not vanish, and let that variable approach zero. The square would diverge while $F_b$ remains bounded. Clearing all denominators by an even positive power substitution now gives an ordinary polynomial sum of squares. Equality on the open positive orthant is polynomial equality everywhere, contradicting Lemma~\ref{lem:obstruction}.

\noindent AI assistance was used.
\end{document}